\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs,tabularx}

\usepackage[numbers]{natbib}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={The dimension dependence of Koldobsky's central lattice slicing inequality},
  pdfauthor={Yiheng Fang}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\Span}{\operatorname{span}}

\title{The dimension dependence of Koldobsky's
central lattice slicing inequality}
\author{Yiheng Fang\\[4pt]\small New York University\\[-1pt]\small \texttt{yf2617@nyu.edu}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
Koldobsky's discrete slicing problem asks how many lattice points of an
origin-symmetric convex body can be captured by a hyperplane through the
origin. We prove that for every \(n\ge 2\), each such body \(K\subset\R^n\)
whose integer points span \(\R^n\) has a central hyperplane containing
at least \(\#(K\cap\Z^n)/(Cn\vol_n(K)^{1/n})\) of its integer points, where
\(C\) is absolute. The coordinate cross-polytope gives a lower bound
of \(n/(2e)\) for the optimal coefficient of \(\vol_n(K)^{1/n}\)
in the corresponding count inequality, so the dimension dependence is linear.
The geometric step is that the section perpendicular to a minimum-width
lattice direction retains at least half the ambient lattice width in its own
lattice. This allows volume estimates to control both counts at large width.
At smaller widths a parity argument compares lattice layers with the
central section. Regev's estimate covers volumes up to \(4^{n^2}\).
\end{abstract}

\vspace{4pt}
{\small
\noindent\textbf{Keywords:} Lattice slicing, lattice width, lattice points, convex bodies\\[2pt]
\noindent\textbf{MSC 2020:} Primary 52C07, 11H06. Secondary 52A20
}

\section{Introduction}

Hyperplane slicing inequalities relate the size of a convex body to the
size of one of its sections. For the lattice-point version, write
\(G(A)=\#(A\cap\Z^n)\) for a bounded set \(A\subset\R^n\).
Koldobsky's central lattice slicing problem asks for the optimal
dimension-dependent constant \(d_n\) in
\begin{equation}\label{eq:slicing}
 G(K)\le d_n\vol_n(K)^{1/n}\max_{H}G(K\cap H),
\end{equation}
where \(K=-K\) is a convex body with
\(\Span_{\R}(K\cap\Z^n)=\R^n\) and \(H\) ranges over linear hyperplanes.
See Giannopoulos, Koldobsky, and Zvavitch \cite[\S8, Question~1]{gkz}
for the formulation.

\begin{theorem}\label{thm:main}
There is an absolute constant \(C>0\) such that for all \(n\ge 2\),
\[
 \frac{n}{2e}\le d_n\le Cn.
\]
In particular, every \(K\) in \eqref{eq:slicing} has a central section
\(K\cap y^\perp\), with \(y\in\Z^n\setminus\{0\}\), for which
\(G(K)\le Cn\vol_n(K)^{1/n}G(K\cap y^\perp)\).
\end{theorem}

The integer normal is a convenient formulation. The lattice points
in any central section span a rational subspace of dimension at most
\(n-1\). The orthogonality equations for an integer basis of this
subspace have a nonzero rational solution, which can be scaled to be
integral. Its orthogonal hyperplane contains all the lattice points
of the given section.

For Euclidean volume, Brunn's concavity principle places a largest
section in any fixed direction through the center of symmetry.
For lattice-point counts, the comparison between parallel sections
can incur an exponential loss. Take the convex hull of
\(\{1\}\times Q\) and \(\{-1\}\times(-Q)\), where \(Q=[0,1]^{n-1}\).
Its layer at first coordinate \(1\) contains \(2^{n-1}\) integer points,
while the central section \(\{0\}\times[-1/2,1/2]^{n-1}\) contains only
the origin. This realizes the factor in the discrete section bound of
Freyer and Henk \cite[Lemma~1.3]{fh-slices}.

Alexander, Henk, and Zvavitch \cite[\S4]{ahz} gave the cross-polytope
example that forces linear growth. Freyer and Henk
\cite[Corollary~1.2]{fh-poly} proved \(d_n=O(n^3(\log n)^2)\)
and proposed linear growth for central sections. Their affine
estimate \cite[(4.15)]{fh-poly} already has a linear coefficient.
Writing \(v=\vol_n(K)^{1/n}\), Regev's central estimate
\cite[Theorem~3.1]{regev} bounds the count ratio by
\(\max\{1,c^{-1}nv\,v^{1/(n-1)}\}\) for an absolute \(c>0\).
For each fixed \(B>1\), this gives a linear coefficient when
\(\vol_n(K)\le B^{n^2}\). The factor \(v^{1/(n-1)}\) can grow
arbitrarily when the volume is unrestricted.

We use Regev's section for \(v\le 4^n\) and a minimum-width normal for
\(v>4^n\). In the latter range, parity suffices when the number of
occupied lattice layers is small. For large width, the width of the
central section controls its lattice covering alongside the ambient
covering. The ambient and sectional counts can then both be estimated
by volume, with bounded multiplicative loss.

\section{Lattice width of a central section}\label{sec:width}

Let \(E\) be an \(m\)-dimensional Euclidean space, \(\Gamma\subset E\)
a full-rank lattice, and \(B=-B\) a convex body in \(E\).
Write \(\det\Gamma\) for its lattice covolume,
\(\Gamma^*=\{y\in E:y\cdot\gamma\in\Z\ \text{for all }\gamma\in\Gamma\}\)
for its dual lattice, and \(h_B(y)=\max_{x\in B}y\cdot x\) for the support
function. The lattice width is
\[
 w_\Gamma(B)=2\min_{y\in\Gamma^*\setminus\{0\}}h_B(y).
\]
The minimum is positive and attained since \(B\) contains a ball about
the origin and \(\Gamma^*\) is discrete.

\begin{lemma}\label{lem:width}
Suppose \(m\ge 2\). Let \(y\) attain the minimum in \(w_\Gamma(B)\), and
put \(a=h_B(y)\), \(H=y^\perp\), \(S=B\cap H\), and
\(\Lambda=\Gamma\cap H\). Then \(\Lambda\) is full rank in \(H\) and
\begin{equation}\label{eq:width-retention}
 w_\Lambda(S)\ge a=\tfrac12 w_\Gamma(B).
\end{equation}
There is \(b\in\Gamma\) such that \(y\cdot b=1\),
\(\Gamma=\Lambda\oplus\Z b\), and
\(\det\Lambda=\|y\|_2\det\Gamma\).
\end{lemma}

\begin{proof}
The pairings of \(y\) with a lattice basis have greatest common divisor
\(1\), since dividing by any larger common divisor would give a dual
vector of smaller support value. Integer basis operations therefore
turn the row of pairings into \((0,\ldots,0,1)\). The first \(m-1\)
basis vectors span \(\Lambda\) over \(\Z\) and the last gives \(b\).
The height of \(b\) above \(H\) is \(1/\|y\|_2\), giving the covolume
identity.

Take \(u\in\Lambda^*\setminus\{0\}\), with the dual taken in \(H\).
Then \(z=u-(u\cdot b)y\) belongs to \(\Gamma^*\), since its pairings
with \(\Lambda\) are integral and \(z\cdot b=0\).
Put \(\beta=h_S(u)\). We first choose a real \(t\) such that
\(h_B(z+ty)=\beta\). The inequality \(u\cdot x+s(y\cdot x)\le\beta\)
imposes on \(s\) an upper bound
\((\beta-u\cdot x)/(y\cdot x)\) when \(y\cdot x>0\), and a lower bound
given by the same expression when \(y\cdot x<0\).
Every lower bound is at most every upper bound. Indeed, if
\(y\cdot x_-=-p<0\) and \(y\cdot x_+=q>0\), then the point
\((q x_-+p x_+)/(p+q)\) lies in \(S\), and its pairing with \(u\) is
at most \(\beta\). Rearranging gives the stated order of the two bounds.
Both families are nonempty, so the supremum of the lower bounds is a
finite feasible \(s\). The inequality also holds for \(x\in S\), with
equality at a maximizer on \(S\). Thus \(h_B(u+sy)=\beta\), and we take
\(t=s+u\cdot b\).

Choose \(j\in\Z\) with \(|j-t|\le 1/2\). The dual vector \(z+jy\)
is nonzero because its orthogonal projection onto \(H\) is \(u\).
The support function is subadditive, and it is even since \(B=-B\).
Consequently,
\[
 a\le h_B(z+jy)\le h_B(z+ty)+|j-t|a\le\beta+a/2.
\]
It follows that \(h_S(u)\ge a/2\) for every nonzero \(u\in\Lambda^*\).
\end{proof}

\begin{lemma}\label{lem:cover}
For every \(m\ge 1\) and every \(B,\Gamma\) as above,
\begin{equation}\label{eq:cover}
 E=\Gamma+\frac{2^m-1}{w_\Gamma(B)}B .
\end{equation}
\end{lemma}

\begin{proof}
In dimension one, if \(B\) has half-length \(q\) and \(\Gamma\) has
spacing \(\ell\), then \(w_\Gamma(B)=2q/\ell\) and a dilation by
\(\ell/(2q)\) covers with its lattice translates.

For \(m\ge 2\), take \(y,H,S,\Lambda,b,a\) as in Lemma~\ref{lem:width}.
Choose \(p\in B\) with \(y\cdot p=a\). Given \(x\in E\), let \(k\)
be a nearest integer to \(y\cdot x\), and set
\(\tau=(y\cdot x-k)/a\). Then \(x-\tau p-kb\in H\) and
\(\tau p\in (1/(2a))B\). By induction and \eqref{eq:width-retention},
some \(\lambda\in\Lambda\) satisfies
\[
 x-\tau p-kb-\lambda\in \frac{2^{m-1}-1}{a}S .
\]
Since \(S\subset B\) and \(B\) is convex, adding the two errors gives
\[
 x-(kb+\lambda)\in \frac{2^m-1}{2a}B. \qedhere
\]
\end{proof}

\section{Counting along a minimum-width direction}\label{sec:count}

For the rest of this section take \(E=\R^n\), \(\Gamma=\Z^n\), and
\(B=K\) in Lemma~\ref{lem:width}. Keep its notation and put
\(R=G(K)/G(S)\). We will use the two bounds
\begin{align}
 R&\le (2\lfloor a\rfloor+1)2^{n-1},\label{eq:parity}\\
 R&\le 2ae^2 \qquad\text{if }a\ge n2^{n-1}.\label{eq:wide}
\end{align}

To prove \eqref{eq:parity}, use the parity argument of
Freyer and Henk \cite[proof of Lemma~1.3]{fh-slices}.
For each integer \(k\) with \(|k|\le a\), the lattice points in the
layer \(y\cdot x=k\) form the translate \(kb+\Lambda\).
Within each of its \(2^{n-1}\) classes modulo \(2\Lambda\) that meet
\(K\), fix a point \(x_0\in K\) from that class.
The map \(x\mapsto(x-x_0)/2\) sends the points of \(K\) in the class
injectively into \(S\cap\Lambda\). Its image is in \(\Lambda\) by the
choice of class and in \(S\) by convexity, symmetry, and equality
of the heights. Summing over the classes and the \(2\lfloor a\rfloor+1\)
possible layers gives \eqref{eq:parity}.

For \eqref{eq:wide} we use the count--volume estimate of Freyer and
Lucas \cite[Proposition~1.6]{fl}, recorded for arbitrary lattices by
Freyer and Henk \cite[(2.8)]{fh-poly}. In an \(m\)-dimensional Euclidean
space \(E\), if a symmetric convex body \(B\) and full-rank lattice
\(\Gamma\) satisfy \(E=\Gamma+rB\) for \(0\le r<1\), then
\begin{equation}\label{eq:count-volume}
 (1-r)^m\vol_m(B)
 \le \#(B\cap\Gamma)\det\Gamma
 \le (1+r)^m\vol_m(B),
\end{equation}
where the volume is taken in \(E\). To see this, assign each point
to a nearest lattice point in the norm with unit ball \(B\), breaking
ties by lexicographic order in lattice coordinates relative to a
fixed basis. The minimum exists and has finitely many minimizers
by discreteness of the lattice. The assignment is measurable by
countable norm comparisons and commutes with lattice translations,
since the order is translation invariant. The cell \(D\) assigned
to the origin is contained in \(rB\), and its lattice translates
partition \(E\). Integrating the sum of their indicators over a
fundamental parallelepiped gives \(\vol_m(D)=\det\Gamma\). The cells
assigned to lattice points in \(B\) are contained in \((1+r)B\).
They cover \((1-r)B\), since any point there differs from its assigned
lattice point by a vector in \(rB\) and \(B=-B\).
This proves \eqref{eq:count-volume}.

If \(a\ge n2^{n-1}\), then Lemmas~\ref{lem:width} and \ref{lem:cover}
show that the covering factors for \(K\) and \(S\) are at most
\((2^n-1)/(2a)\) and \((2^{n-1}-1)/a\), respectively. Both are at most
\(1/n\), so apply \eqref{eq:count-volume} with \(r=1/n\) to both bodies
in their respective spaces. By Brunn's concavity principle
\cite[Theorem~1.2.1]{agm}, the \((n-1)\)-dimensional volume of a section
parallel to \(H\), raised to the power \(1/(n-1)\), is concave as a
function of its normal offset. It is even by symmetry, so its
maximum occurs at zero. Integrating the section volumes over the
normal interval of length \(2a/\|y\|_2\) gives
\(\vol_n(K)\le (2a/\|y\|_2)\vol_{n-1}(S)\). Since
\(\det\Lambda=\|y\|_2\), we get
\[
 R\le
 \frac{(1+1/n)^n}{(1-1/n)^{n-1}}\,
 \frac{\vol_n(K)\det\Lambda}{\vol_{n-1}(S)}
 \le 2ae^2.
\]
Here \((1+1/n)^n\le e\) and
\((1-1/n)^{-(n-1)}=(1+1/(n-1))^{n-1}\le e\).

\section*{Data and code availability}
This preprint presents a theoretical mathematical proof; no external empirical datasets were generated or analyzed.

\bibliographystyle{plain}
\begingroup
\raggedright
\bibliography{refs}
\endgroup
\end{document}